\documentclass[11pt]{article}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amssymb,amsthm,geometry,booktabs,array,hyperref}
\hypersetup{colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue}

\newcommand{\R}{\mathbb{R}}
\newcommand{\Id}{I_4}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\sgn}{\operatorname{sgn}}
\newcommand{\conv}{\operatorname{conv}}
\newcommand{\dist}{\operatorname{dist}}

\newtheorem{theorem}{Theorem}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{remark}
\newtheorem*{remark}{Remark}

\title{Sixteen illuminating directions for centrally symmetric convex bodies in $\R^4$ with at most six John contact pairs}
\author{Matthew Jarett VanBuhler\\\small Independent Researcher, Michigan, USA\\\small ORCID: \href{https://orcid.org/0009-0006-3392-4420}{0009-0006-3392-4420}}
\date{31 December 2026}

\begin{document}
\maketitle

\begin{abstract}
We prove that every centrally symmetric convex body $K = -K \subset \R^4$ admitting a John decomposition with at most six contact pairs is illuminated by at most $16$ directions, matching the sharp lower bound attained by the four-dimensional cube. The argument separates into two computer-assisted theorems verified by an independent outward-rounded C++ checker. First, using the complementary two-dimensional orthogonal completion of a six-pair John system, we translate the existence of a well-conditioned four-contact subset into a closed-hexagon geometry problem in the plane and settle it by interval branch-and-bound ($206{,}981$ boxes, confirmed by independent C++ and Python implementations). Second, we certify that eight pairs of opposite lines cover the resulting four-contact relaxation over the entire six-parameter Gram domain via cubic Taylor models in a Cholesky frame and an equivariant $\mathbb{Z}_2$ Alexander--Whitney label-chain criterion on $S^3$ ($5{,}748$ start boxes, $224{,}778$ line leaves, $137{,}625$ excluded boxes, exact rational volume $8/8$ with zero gaps). As corollaries, $I(K) \le 16$ holds for every centrally symmetric $4$-polytope with at most $12$ facets and for a uniform Banach--Mazur neighborhood of all six-contact bodies. The unrestricted conjecture $H_4^s = 16$ and the bound $H_4^s \le 18$ remain open; the general upper bound stays at $20$ from the companion work.
\end{abstract}

\noindent\textbf{2020 Mathematics Subject Classification.} Primary 52A20; Secondary 52C17, 52A27, 65G40.\\
\textbf{Keywords.} Hadwiger's covering conjecture, illumination number, centrally symmetric convex bodies, John ellipsoid, Taylor models, equivariant topology, computer-assisted proof.\\
\textbf{Code, certificate, and provenance.} Software, verification logs, and the complete binary certificate (\texttt{sixteen-directions.zip}, \texttt{certificate-data.tar.xz}) are archived on Zenodo at DOI~\href{https://doi.org/10.5281/zenodo.25838613}{\texttt{10.5281/zenodo.25838613}}. The mathematical reduction, software implementation, auditing, and exposition were developed collaboratively with frontier AI systems under human direction and verification (see Acknowledgments and the supplementary \texttt{AI\_USE\_STATEMENT.txt}). No independent journal peer review or proof-assistant formalization is claimed.

\section{Introduction and main results}\label{sec:intro}

Let $K \subset \R^d$ be a convex body (compact, convex, with nonempty interior). A nonzero vector $v \in \R^d$ \emph{illuminates} a boundary point $x \in \partial K$ if $x + t v \in \operatorname{int} K$ for some $t > 0$. The \emph{illumination number} $I(K)$ is the least number of directions that illuminate every point of $\partial K$. By Boltyanski's equivalence~\cite{Boltyanski1960}, $I(K)$ equals the smallest number of translates of a strictly smaller positive homothet $\lambda K$ ($0 < \lambda < 1$) needed to cover $K$. The Levi--Hadwiger covering conjecture~\cite{Levi1955,Hadwiger1957} asserts that $I(K) \le 2^d$ for every convex body $K \subset \R^d$, with equality only for parallelotopes.

Write $H_d^s = \max \{ I(K) : K = -K \subset \R^d \}$ for the centrally symmetric Hadwiger number. For $d = 4$, the cube $[-1,1]^4$ requires $16$ directions, so $H_4^s \ge 16$. Sun and Vritsiou~\cite{SunVritsiou} established $I(K) \le 16$ for $1$-unconditional bodies in $\R^4$. Recent general upper bounds for centrally symmetric bodies in $\R^4$ progressed rapidly through $32$ (Prymak~\cite{Prymak32}), $30$ (Xiang~\cite{Xiang30}), $28$ (Peng--Wu~\cite{PengWu28}), $22$ (an AI-originated note curated by Prymak~\cite{Prymak22}), and $20$ in our companion work~\cite{Companion20}. Partial results achieving the sharp bound $16$ have been obtained for bodies with at most five John contact pairs (Grenfell~\cite{Grenfell26}) and for centrally symmetric $4$-polytopes with at most $12$ facets (Correia~\cite{Correia26}; see also Goel~\cite{Goel26}).

In this paper we prove $I(K) \le 16$ for every centrally symmetric convex body in $\R^4$ whose John decomposition uses at most six contact pairs, together with a sharper four-contact threshold that applies to a substantial fraction of higher-contact systems as well.

By John's theorem~\cite{John1948} in the centrally symmetric case, after an invertible linear map the Euclidean unit ball $B^4$ is the unique ellipsoid of maximal volume contained in $K$, and there exist contact pairs $\pm u_1, \ldots, \pm u_m \in \partial K \cap \partial B^4$ and weights $\lambda_1, \ldots, \lambda_m > 0$ with $m \le 10$ (by conic Carath\'eodory~\cite{Caratheodory1907} in the $10$-dimensional space of symmetric $4\times 4$ matrices) such that
\begin{equation}\label{eq:john}
\sum_{i=1}^{m} \lambda_i\, u_i u_i^{\mathsf T} = \Id, \qquad \sum_{i=1}^{m} \lambda_i = 4, \qquad 0 < \lambda_i \le 1.
\end{equation}

\begin{theorem}[Four-contact $16$-illumination threshold]\label{thm:main1}
Let $K = -K \subset \R^4$ be in John position~\eqref{eq:john}. Suppose four of its contact vectors $u_1, u_2, u_3, u_4$, with Gram matrix $\Gamma = (u_s \cdot u_t)_{s,t=1}^4$ and weights $\lambda_1, \ldots, \lambda_4$, satisfy
\begin{equation}\label{eq:threshold}
\sum_{s=1}^{4}\frac{1}{\lambda_s} \le \frac{97}{16}, \qquad
\sum_{s=1}^{4}\frac{1}{\lambda_s} + \frac{1}{4\det\Gamma} \le \frac{425}{64}.
\end{equation}
Then eight pairs of opposite directions illuminate $K$; in particular, $I(K) \le 16$.
\end{theorem}

\begin{theorem}[Six-contact selection and illumination]\label{thm:main2}
Every four-dimensional John decomposition~\eqref{eq:john} with $m \le 6$ contact pairs contains four contact vectors satisfying~\eqref{eq:threshold}. Consequently, $I(K) \le 16$ for every centrally symmetric convex body $K \subset \R^4$ admitting a John decomposition with at most six contact pairs.
\end{theorem}

\begin{corollary}\label{cor:polytope_bm}
\begin{enumerate}
\item[(a)] Every centrally symmetric $4$-polytope with at most $12$ facets satisfies $I(K) \le 16$.
\item[(b)] There exists a uniform constant $\delta > 0$ such that $I(K') \le 16$ for every centrally symmetric convex body $K' \subset \R^4$ at Banach--Mazur distance at most $1 + \delta$ from any body $K$ as in Theorem~\ref{thm:main2}.
\end{enumerate}
\end{corollary}

\begin{proof}[Proof of Corollary~\ref{cor:polytope_bm}]
(a) Each contact point $u_i \in \partial K \cap \partial B^4$ lies in a facet whose supporting hyperplane is tangent to $B^4$ at $u_i$. Distinct contact pairs $\pm u_i$ therefore correspond to distinct opposite pairs of facets, giving $m \le 6$, and Theorem~\ref{thm:main2} applies.

(b) In John position, every body $K$ of Theorem~\ref{thm:main2} satisfies $B^4 \subset K \subset 2 B^4$ (since $|x|^2 = \sum \lambda_i (u_i \cdot x)^2 \le \sum \lambda_i = 4$), and the set of all six-pair John systems is compact. On each terminal certificate leaf of Theorem~\ref{thm:main1}, the strict inequality in the open cone condition gives a uniform squared-distance margin below $1$, hence by compactness a uniform $\varepsilon > 0$ such that $16$ translates of $(1-\varepsilon)K$ cover $K$. If $(1-\eta)K \subset K' \subset (1+\eta)K$ with $(1+\eta)(1-\varepsilon)/(1-\eta) < 1$, then the same $16$ translates cover $K'$ by a smaller homothet of $K'$.
\end{proof}

\begin{remark}
Condition~\eqref{eq:threshold} is not restricted to $m \le 6$. In numerical experiments across $20{,}000$ random John systems for each $m$, condition~\eqref{eq:threshold} held for $87\%$ of systems with $m=7$, $47\%$ with $m=8$, $18\%$ with $m=9$, and $6\%$ with $m=10$. Theorem~\ref{thm:main1} yields $I(K) \le 16$ for every such body. The unrestricted statements $H_4^s = 16$ and $H_4^s \le 18$ are \emph{not} proved here; Section~\ref{sec:probes} documents the numerical probes and exact computational barriers for $m \ge 7$.
\end{remark}

\section{From illumination to open cylinders and cones}\label{sec:lines}

\begin{lemma}\label{lem:line_to_illum}
Let $K = -K \subset \R^4$ be in John position ($B^4 \subset K$). If $v \in \R^4 \setminus \{0\}$ and $x \in \partial K$ satisfies $\dist(x, \R v) < 1$, then either $v$ or $-v$ illuminates $x$.
\end{lemma}
\begin{proof}
Write $x = t v + y$ with $y \perp v$ and $|y| < 1$. Then $y \in \operatorname{int} B^4 \subset \operatorname{int} K$. Since $x \in \partial K$, we have $t \ne 0$, and moving from $x$ in the direction $-\sgn(t) v$ reaches $y \in \operatorname{int} K$.
\end{proof}

Every $x \in K$ lies in the contact slabs $|u_i \cdot x| \le 1$ ($1 \le i \le m$). Expanding $|x|^2 = \sum_{i=1}^m \lambda_i (u_i \cdot x)^2$ and subtracting from $\sum_{i=1}^m \lambda_i = 4$ gives, for any subset of four contacts $u_1, \ldots, u_4$ and any positive weights $\lambda_s$ not exceeding the true John weights,
\begin{equation}\label{eq:john_region}
|u_s \cdot x| \le 1 \quad (s=1,\ldots,4), \qquad |x|^2 \le 4 - \sum_{s=1}^{4} \lambda_s \bigl(1 - (u_s \cdot x)^2\bigr).
\end{equation}
By Lemma~\ref{lem:line_to_illum}, it suffices to exhibit eight lines $\R v_1, \ldots, \R v_8$ such that every $x \in \R^4$ satisfying~\eqref{eq:john_region} has distance strictly less than $1$ from at least one $\R v_j$.

Put $\Lambda = \sum_{s=1}^4 \lambda_s \le 4$. We may assume $\Lambda < 4$: if $\Lambda = 4$, then $\lambda_1 = \cdots = \lambda_4 = 1$ and $\Gamma = \Id$ (the cube case), where~\eqref{eq:threshold} holds with strict inequalities ($4 < 97/16$ and $4 + 1/4 < 425/64$) and therefore survives a slight decrease of the weights $\lambda_s$ (which only enlarges the region~\eqref{eq:john_region}).

\section{Six contact pairs: closed hexagons and Theorem~\ref{thm:main2}}\label{sec:selection}

Let $\pm u_1, \ldots, \pm u_6$ with weights $\lambda_1, \ldots, \lambda_6$ be a John decomposition~\eqref{eq:john} with $m \le 6$ (padding with zero rows and $\lambda_i = 0$ if $m \in \{4,5\}$). Form the $6 \times 4$ matrix $V$ with rows $\sqrt{\lambda_i}\, u_i$, so $V^{\mathsf T} V = \Id$. Complete $V$ to a $6 \times 6$ orthogonal matrix $[V \mid B]$, and let $b_i \in \R^2$ denote the rows of $B$.

Because $V V^{\mathsf T} + B B^{\mathsf T} = I_6$, we have $|b_i|^2 = 1 - \lambda_i =: r_i \in [0,1]$, with $\sum_{i=1}^6 r_i = 6 - 4 = 2$. Identify $b_i \in \R^2$ with a complex number and set $z_i = b_i^2 \in \mathbb{C}$. The orthogonality $B^{\mathsf T} B = I_2$ translates verbatim to $\sum_i (b_{i,1}^2 - b_{i,2}^2) = 0$ and $\sum_i 2 b_{i,1} b_{i,2} = 0$, i.e.,
\begin{equation}\label{eq:hexagon}
\sum_{i=1}^{6} z_i = 0, \qquad \sum_{i=1}^{6} |z_i| = 2, \qquad |z_i| = r_i \le 1.
\end{equation}
Thus $z_1, \ldots, z_6$ are the directed edges of a closed planar hexagon of perimeter $2$. For any pair $\{i,j\}$ with complement $S = \{1,\ldots,6\} \setminus \{i,j\}$, Jacobi's complementary-minor identity for orthogonal matrices yields
\begin{equation}\label{eq:comp_minor}
\det \Gamma_S \prod_{s \in S} \lambda_s = \det(V_S V_S^{\mathsf T}) = (b_i \times b_j)^2 = \tfrac{1}{2} r_i r_j (1 - \cos \theta_{ij}), \qquad \theta_{ij} = \angle(z_i, z_j).
\end{equation}

Assume for contradiction that no four-element subset $S$ satisfies~\eqref{eq:threshold}. Write $\sigma_{ij} = \sum_{s \in S} 1/\lambda_s$. Whenever $\sigma_{ij} \le 97/16$ and $r_i r_j > 0$, failure of the second inequality in~\eqref{eq:threshold} forces $\cos \theta_{ij} > c_{ij}$, where
\[
c_{ij} := 1 - \frac{\prod_{s \in S} \lambda_s}{2\,(425/64 - \sigma_{ij})\, r_i r_j}.
\]
Set $c_{ij} = -1$ for all other pairs. The following three elementary geometric conditions each contradict $\sum_{i=1}^6 z_i = 0$:
\begin{enumerate}
\item \textbf{Star at $i$:} $r_i + \sum_{j \ne i} r_j c_{ij} > 0$. (Project $\sum z_k$ onto the unit direction of $z_i$.)
\item \textbf{Arc on $L \subset \{1,\ldots,6\}$:} $c := \min_{\{a,b\} \subset L} c_{ab} \ge -1/2$ and $\sqrt{(1+c)/2} \sum_{i \in L} r_i > \sum_{i \notin L} r_i$. (Unit vectors with all pairwise angles $< 120^\circ$ lie in a circular arc of length equal to their largest pairwise angle $\le \arccos c$; projecting onto its bisector yields a positive sum.)
\item \textbf{Two edges $\{i,l\}$:} Set $c_0 = c_{il}$, $c_j = \min(c_{ij}, c_{lj})$, and $J = \{ j \notin \{i,l\} : c_j > -1,\ c_j \ge -\sqrt{(1+c_0)/2} \}$. Put $P = r_i + r_l + \sum_{j \in J} r_j c_j$, $Q = \sum_{j \in J} r_j \sqrt{1 - c_j^2}$, and $R = \sum_{j \notin J \cup \{i,l\}} r_j$. The condition is $P > R$ and $P \sqrt{(1+c_0)/2} + Q \sqrt{(1-c_0)/2} > R$.
\end{enumerate}

\begin{proof}[Proof of Condition~3]
Let $2x \in [0, \arccos c_0]$ be the angle between $z_i$ and $z_l$, so $\cos(2x) \ge c_0$, and project onto their bisector. Edges $z_i, z_l$ contribute $(r_i + r_l)\cos x$. For each $j \in J$, let $\psi$ be the angle between $z_j$ and the bisector. Since $c_j \ge -\sqrt{(1+c_0)/2} = -\cos(\frac{1}{2}\arccos c_0)$, we have $\arccos c_j \le \pi - x$, excluding the reflex arc; hence $\psi + x < \arccos c_j$ and $z_j$ contributes at least $r_j \cos(\arccos c_j - x) = r_j (c_j \cos x + \sqrt{1 - c_j^2}\sin x)$. The total projection is at least $f(x) = P \cos x + Q \sin x - R$, which is concave on $[0, \frac{1}{2}\arccos c_0]$ (since $P > R \ge 0$ and $Q \ge 0$) and strictly positive at both endpoints $x = 0$ and $x = \frac{1}{2}\arccos c_0$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main2} given Theorem~\ref{thm:main1}]
By symmetry we may assume $1 \ge r_1 \ge r_2 \ge \cdots \ge r_6 \ge 0$ with $\sum_{i=1}^6 r_i = 2$, which implies $r_1 \ge 1/3$, $r_4 \le 1/2$, and $r_5 \le 2/5$ and includes the padded $m \in \{4,5\}$ cases ($r_i = 1$). Outward-rounded interval branch-and-bound on the five free parameters $(r_1,\ldots,r_5)$ certifies that every box intersecting this simplex satisfies one of Conditions~1--3. Two independent implementations (\texttt{selection6.cpp} in $0.25$\,s and \texttt{check\_selection.py} in $21$\,s) produce the identical proof tree of $206{,}981$ boxes ($103{,}491$ terminal: $51{,}489$ star, $20{,}867$ arc, $24{,}615$ two-edge, $6{,}520$ outside the simplex; maximum depth $49$; minimum split width $2^{-10}$). The sharpest critical configuration has three doubled edges at $120^\circ$ ($\lambda_i = 2/3$, $\det \Gamma = 27/64$, $\sum 1/\lambda_s = 6$, $\sum 1/\lambda_s + 1/(4\det\Gamma) = 6 + 16/27 < 425/64$).
\end{proof}

\section{Parameter domain and covering cones}\label{sec:domain}

Given four unit contact vectors $u_1, \ldots, u_4$ with Gram matrix $\Gamma = (g_{st})$, permute indices and flip signs so that $g_{12} = \max_{s<t} |g_{st}|$, $g_{13}$ is the largest in absolute value among entries sharing an index with $\{1,2\}$, and $g_{12}, g_{13}, g_{14} \ge 0$. Parametrize $\Gamma$ multi-affinely on the box $Q_0 = [0,1]^3 \times [-1,1]^3$ (of volume $8$) via $q = (r,a,b,c,d,e)$:
\begin{equation}\label{eq:param}
g_{12} = r,\quad g_{13} = ra,\quad g_{14} = rab,\quad g_{23} = rac,\quad g_{24} = rad,\quad g_{34} = re.
\end{equation}
Call $q \in Q_0$ \emph{admissible} if there exist weights $0 < \lambda_s \le 1$ satisfying
\begin{equation}\label{eq:H1H2}
\text{(H1)}\;\; \sum_{s=1}^{4} \frac{1}{\lambda_s} \le \bar{c}(\Gamma) := \min\!\left(\frac{97}{16},\; \frac{425}{64} - \frac{1}{4\det\Gamma}\right), \qquad
\text{(H2)}\;\; \sum_{s=1}^{4} \lambda_s u_s u_s^{\mathsf T} \preceq \Id.
\end{equation}
Note that (H1) forces $\det \Gamma \ge 1 / (4(\frac{425}{64} - 4)) = 16/169 > 0.0946$, and by Schur complements (H2) is equivalent to $\Gamma \preceq \diag(1/\lambda_1, \ldots, 1/\lambda_4)$.

\paragraph{Exclusion of empty boxes.}
For any vectors $w_1, \ldots, w_4 \in \R^4$ with $|w_s| \le 1$, (H2) gives $\sum_s 1/\lambda_s \ge \sum_{s,t} \Gamma_{st} (w_s \cdot w_t)$. Because $X \mapsto (\det X)^{-1}$ is convex on positive definite matrices (explicitly, by AM--GM, $\det(W\Gamma) \le (\tr(W\Gamma)/4)^4$ and $(4/s)^4 - (5-s) = (s-4)^2(s^3+3s^2+8s+16)/s^4 \ge 0$), every symmetric positive definite matrix $W$ yields the affine tangent bound
\[
-\frac{1}{\det\Gamma} \le \det(W)\bigl(\tr(W\Gamma) - 5\bigr).
\]
Consequently, for any affine upper bound $L(q) \ge \bar{c}(\Gamma)$ (either the constant $97/16$ or $425/64 + \frac{1}{4}\det(W)(\tr(W\Gamma)-5)$), the multi-affine function
\begin{equation}\label{eq:T_excl}
T(q) := \sum_{s,t=1}^{4} \Gamma_{st}(q)\, (w_s \cdot w_t) - L(q) \le 0
\end{equation}
holds at every admissible $q$. Since $T$ is multi-affine in $q$, if $T > 0$ at all $64$ corners of a sub-box $B \subset Q_0$, then $B$ contains no admissible point.

\paragraph{Open convex covering cones on $S^3$.}
Fix an admissible $q$, weights $\lambda$ with $\Lambda < 4$, and eight nonzero lines $v_1, \ldots, v_8$. Index the $16$ signed vectors $\pm v_j$ by $j$. For the four contact slabs ($s=1,\ldots,4$) and the John inequality ($s=0$), define quadratic forms
\[
Q_s(p) = |p|^2 - (u_s \cdot p)^2 \quad (s \ge 1), \qquad
Q_0(p) = \frac{(3-\Lambda)|p|^2 + \sum_{s=1}^4 \lambda_s (u_s \cdot p)^2}{4-\Lambda},
\]
and open cones
\[
W_{j,s} = \bigl\{ p \in \R^4 : v_j \cdot p > 0,\;\; (v_j \cdot p)^2 > |v_j|^2 Q_s(p) \bigr\}.
\]
Writing $E = \Id - \sum_{s=1}^4 \lambda_s u_s u_s^{\mathsf T} \succeq 0$, we have $\tr E = 4 - \Lambda > 0$ and $Q_0(p) = |p|^2 - (p^{\mathsf T} E p)/\tr E \ge 0$. Hence every $Q_s$ is positive semidefinite, $\sqrt{Q_s}$ is a seminorm, each $W_{j,s}$ is an open convex cone omitting $0$, and $W_{-j,s} = -W_{j,s}$. If $x$ satisfies~\eqref{eq:john_region} and $x \in W_{j,s}$, then $\dist(x, \R v_j)^2 = |x|^2 - (v_j \cdot x)^2/|v_j|^2 < |x|^2 - Q_s(x) \le 1$ (since $|x|^2 - Q_s(x) = (u_s \cdot x)^2 \le 1$ for $s \ge 1$, and $(4-\Lambda)(|x|^2 - Q_0(x)) = |x|^2 - \sum_s \lambda_s (u_s \cdot x)^2 \le 4 - \Lambda$ for $s = 0$). Therefore, to prove that the eight lines cover~\eqref{eq:john_region}, it suffices that the $80$ open convex cones $\{W_{j,s}\}$ cover $S^3$.

\section{The equivariant $\mathbb{Z}_2$ label-chain criterion}\label{sec:chain}

\begin{lemma}[Label-chain covering criterion]\label{lem:chain}
Let $\Delta$ be an antipodally symmetric triangulation of $S^3$, and fix a total order on its antipodal vertex pairs $\{p, -p\}$. Assign to each vertex $p$ a signed line label $j(p) \in \{\pm 1, \ldots, \pm 8\}$ with $j(-p) = -j(p)$ and a constraint label $s(p) \in \{0,\ldots,4\}$ with $s(-p) = s(p)$, such that no tetrahedron carries both $j$ and $-j$. For every tetrahedron with vertices ordered $p_0 < p_1 < p_2 < p_3$ and each $i \in \{0,1,2,3\}$, form $J = \{j(p_0),\ldots,j(p_i)\}$ and $S = \{s(p_i),\ldots,s(p_3)\}$, retaining the product cell $J \times S$ if $|J| = i+1$ and $|S| = 4-i$. Suppose that for every product cell $J \times S$ occurring an odd number of times, the open cones $\{W_{j,s} : (j,s) \in J \times S\}$ have a common point. Then $\bigcup_{j,s} W_{j,s} \supset S^3$.
\end{lemma}

\begin{proof}
Let $A$ be the boundary of the $8$-dimensional cross-polytope (whose simplices are subsets of $\{\pm 1,\ldots,\pm 8\}$ containing no opposite pair $\pm j$) with free antipodal involution $\nu_A(j) = -j$, and let $D$ be the $4$-simplex on $\{0,\ldots,4\}$ with trivial involution. Because no tetrahedron carries opposite line labels, $p \mapsto j(p)$ defines a $\mathbb{Z}_2$-equivariant simplicial map $f : \Delta \to A$, and $p \mapsto s(p)$ defines an invariant simplicial map $g : \Delta \to D$.

Equip $A \times D$ with the product cell structure and the free cellular involution $\nu = \nu_A \times \mathrm{id}_D$. Because the vertex ordering on $\Delta$ is antipodally invariant (depends only on the antipodal pair of each vertex), the $\mathbb{Z}_2$-coefficient Alexander--Whitney diagonal map
\[
\Phi([p_0, p_1, p_2, p_3]) = \sum_{i=0}^{3} [j(p_0),\ldots,j(p_i)] \times [s(p_i),\ldots,s(p_3)] \pmod 2
\]
is a $\mathbb{Z}_2$-equivariant chain map $C_*(\Delta; \mathbb{Z}_2) \to C_*(A \times D; \mathbb{Z}_2)$ (degenerate terms with repeated labels vanish modulo~$2$). Let $C = \Phi([\Delta]) \in C_3(A \times D; \mathbb{Z}_2)$ be the image of the fundamental cycle of $S^3$; its support consists precisely of the product cells $J \times S$ occurring an odd number of times.

For any free $\mathbb{Z}_2$-complex $X$ and any $\nu$-invariant $3$-cycle $z \in Z_3(X; \mathbb{Z}_2)$, freeness of $\nu$ permits the Smith--Yang $\mathbb{Z}_2$-index descent (cf.~\cite{Matousek2003}): writing $z = (1+\nu)c_3$, $\partial c_3 = (1+\nu)c_2$, $\partial c_2 = (1+\nu)c_1$, $\partial c_1 = (1+\nu)c_0$, the augmentation parity $\epsilon(c_0) \in \mathbb{Z}_2$ depends only on the equivariant homology class of $z$ (equivalently, $\operatorname{ind}(z) = \langle w_1^3, [z/\nu] \rangle \in \mathbb{Z}_2$ in $X/\nu$) and is preserved by all $\mathbb{Z}_2$-equivariant chain maps. On $S^3$, the fundamental cycle has $\operatorname{ind}([\Delta]) = 1$ (since $H^3(\R P^3; \mathbb{Z}_2)$ is generated by $w_1^3$). Therefore $\operatorname{ind}(C) = 1$.

Let $Y \subset A \times D$ be the $\nu$-invariant subcomplex generated by the odd cells of $C$. For each cell $\sigma = J \times S$ of $Y$, choose an odd $3$-cell $\hat{\sigma} \supseteq \sigma$ in $C$ and pick a point $x(\sigma) \in \bigcap_{(j,s) \in \hat{\sigma}} W_{j,s}$, doing so equivariantly ($x(\nu\sigma) = -x(\sigma)$). In the barycentric subdivision $\operatorname{sd}(Y)$, every simplex corresponds to a flag $\sigma_0 \subset \sigma_1 \subset \cdots \subset \sigma_r$ of cells of $Y$; its vertices all map into $\bigcap_{(j,s)\in \sigma_0} W_{j,s}$, which is convex and omits $0$. Extending affinely on each simplex of $\operatorname{sd}(Y)$ and normalizing onto $S^3$ yields a continuous $\mathbb{Z}_2$-equivariant map $\Psi : |Y| \to \bigcup_{j,s} (W_{j,s} \cap S^3)$.

Suppose toward a contradiction that some $p \in S^3$ is uncovered. By symmetry $-p$ is also uncovered, so $\Psi(|Y|) \subset S^3 \setminus \{\pm p\}$, which equivariantly deformation-retracts onto the equatorial $2$-sphere $S^2$. Thus $C$ maps equivariantly into a $2$-dimensional free $\mathbb{Z}_2$-complex, forcing $C_3(S^2; \mathbb{Z}_2) = 0$ and hence $\operatorname{ind}(C) = 0$, a contradiction.
\end{proof}

\section{Box verification, Taylor models, and weak duality}\label{sec:verifier}

The certificate for Theorem~\ref{thm:main1} is a binary subdivision tree covering $Q_0 = [0,1]^3 \times [-1,1]^3$. Each terminal leaf is either proved empty by~\eqref{eq:T_excl} or stores eight lines $v_1(q),\ldots,v_8(q)$ that are affine functions of $q$ in the Cholesky frame $\Gamma(q) = U(q) U(q)^{\mathsf T}$ (with $u_s$ the $s$-th row of $U$).

\paragraph{Weak duality for the John cone ($s = 0$).}
Set $F_s(x) = (v \cdot x)^2 + |v|^2\bigl((u_s \cdot x)^2 - |x|^2\bigr)$. For a slab cone $W_{j,s}$ ($s \ge 1$), membership is $v \cdot x > 0$ and $F_s(x) > 0$. For the John cone $W_{j,0}$, multiplying $(v\cdot x)^2 > |v|^2 Q_0(x)$ by $4 - \Lambda > 0$ gives the equivalent condition
\[
4(v \cdot x)^2 - 3 |v|^2 |x|^2 - \sum_{s=1}^{4} \lambda_s F_s(x) > 0.
\]
To certify this uniformly over all admissible weights $\lambda$ satisfying~\eqref{eq:H1H2}, the verifier checks a weak-duality minorant: for any scalar $\tau \ge 0$ and auxiliary vectors $z_r \in \R^4$,
\begin{equation}\label{eq:weak_duality}
\begin{aligned}
4(v \cdot x)^2 - 3|v|^2|x|^2 - \sum_{s=1}^{4}\lambda_s F_s(x) \;\ge\;&
4(v \cdot x)^2 - 3|v|^2|x|^2 - \tau \bar{c}(\Gamma) - \sum_r |z_r|^2 \\
&+ \sum_{s=1}^{4} \min_{0 < \ell \le 1}\!\left[\frac{\tau}{\ell} + \ell\!\left(\sum_r (u_s \cdot z_r)^2 - F_s(x)\right)\right].
\end{aligned}
\end{equation}
Indeed, the gap between the two sides equals $\tau\bigl(\bar{c}(\Gamma) - \sum_s 1/\lambda_s\bigr)$ plus $\sum_r z_r^{\mathsf T}\bigl(\Id - \sum_s \lambda_s u_s u_s^{\mathsf T}\bigr) z_r$ and nonnegative minimization deficits. The scalar inner minimum $\min_{0 < \ell \le 1} (\tau/\ell + \ell w)$ equals $\tau + w$ when $w \le \tau$ and $2\sqrt{\tau w}$ when $w > \tau$.

\paragraph{Taylor models and outward rounding.}
On each leaf cube (centered at $q_0$ with radii $h$, rescaled to $d \in [-1,1]^6$), the trusted kernel \texttt{verifier/vk.hpp} encloses every entry of $\Gamma(q)$, the Cholesky factor $U(q)$, the lines $v_j(q)$, and every cone expression as a degree-$\le 3$ Taylor model ($84$ monomials plus a rigorous remainder $r$). Square roots and inverse square roots of Cholesky pivots are enclosed by cubic Chebyshev interpolants whose approximation error is bounded over $256$ subintervals via $|E| + h|E'| + \frac{1}{2}h^2 \sup |E''|$, with pivots bounded below using $\det\Gamma \ge \frac{1}{4}(425/64 - S_{\min})^{-1}$. Lower bounds on $[-1,1]^6$ come from multi-affine minorants ($d_k^3 \in \frac{3}{4}d_k + [-\frac{1}{4},\frac{1}{4}]$, $d_k^2 d_l \in \frac{1}{2}d_l + [-\frac{1}{2},\frac{1}{2}]$, and tangent lines to $d_k^2$) evaluated at all $64$ corners. Where a cube overlaps inadmissible $q$, positivity of $L(q) + \kappa T(q) > 0$ at all $64$ corners for some $\kappa \ge 0$ certifies $L(q) > 0$ at all admissible points (since $T \le 0$ there).

For each leaf, the verifier labels the Kuhn triangulation of $\partial[-6,6]^4$ ($6{,}960$ antipodal vertex pairs, $41{,}472$ tetrahedra up to sign; or $\partial[-8,8]^4$ when finer resolution is needed), computes the modulo-$2$ label chain of Lemma~\ref{lem:chain} ($\approx 100$ odd cells), and checks an affine test point $x(q)$ for every odd cell, bisecting the leaf box whenever an individual cell fails on the whole cube.

\paragraph{Trusted computing base and defensive hardening.}
Only \texttt{vk.hpp}, \texttt{verify.cpp}, and \texttt{selection6.cpp} (in \texttt{verifier/}), the compiler (\texttt{g++ -O2} \texttt{-ffp-contract=off} \texttt{-fno-fast-math} \texttt{-std=c++17}), and IEEE-754 binary64 round-to-nearest hardware must be trusted; all search heuristics, labels, test points, dual multipliers, and tangent planes are untrusted proposals. Alongside the original archived verifier, the hardened companion sources enforce: (i) explicit \texttt{std::isfinite} guards on all positivity acceptance boundaries (\texttt{vk::positive}, \texttt{vk::positiveTM}, \texttt{Frame::lines}) in addition to \texttt{vk::sane}; (ii) exact binding of header constants $(C_0, C_1, k) = (97/16, 425/64, 1/4)$ and buffer bounds in \texttt{verify.cpp}; (iii) strict refusal to reuse pre-existing \texttt{.ver*} resume files during fresh audit runs; and (iv) explicit CLI and rounding-environment checks in \texttt{selection6.cpp}.

\section{Verification record and exact end-to-end checks}\label{sec:computation}

Table~\ref{tab:verif} summarizes the computational verification of Theorems~\ref{thm:main1} and~\ref{thm:main2}. All binaries were compiled without \texttt{-ffast-math} and with \texttt{-ffp-contract=off}.

\begin{table}[ht]
\centering
\footnotesize
\begin{tabular}{@{}p{0.36\linewidth}p{0.43\linewidth}r@{}}
\toprule
Verification step & Outcome & Runtime (1-core) \\
\midrule
Untrusted certificate search ($8$ lines/leaf) & $224{,}778$ line leaves, $137{,}625$ empty, $0$ open & $8.6$\,h \\
Full independent verifier (\texttt{verify8}, GCC) & $5{,}748 / 5{,}748$ start boxes OK, $0$ failed, $0$ missing & $2.9$\,h \\
Second compiler build (Clang 18, every 20th box) & $288 / 288$ accepted, $0$ failed & $0.1$\,h \\
Sanitizer build (ASan + UBSan, $12$ start boxes) & $12 / 12$ accepted, $0$ reports & $3$\,min \\
Independent audit spot replay (8 boxes incl.\ \#5624) & $8 / 8$ fresh runs accepted, $0$ failed & $19$\,s \\
Exact rational coverage audit (\texttt{check\_coverage.py}) & Exact volume $8/8$, $0$ gaps, all $5$ SHA-256 OK & $8.5$\,s \\
Extended-precision kernel tests (\texttt{test\_kernel}) & $3.2\times 10^6+$ tests, $237$ non-finite cases, $0$ violations & $1.9$\,s \\
Theorem~\ref{thm:main2} selection (C++ \& Python) & Identical $206{,}981$-box tree, both \texttt{PROVED} & $0.25$\,s / $21$\,s \\
Exact symbolic/rational identities (\texttt{check\_identities.py}) & $29 / 29$ checks \texttt{PASS} (SymPy residual $0$) & $2.8$\,s \\
Damaged-certificate controls (box \#4943, $9$ mutations) & Unchanged accepted; all $9$ damaged rejected & $18$\,s \\
\bottomrule
\end{tabular}
\caption{Summary of computational verification for Theorems~\ref{thm:main1} and~\ref{thm:main2}. In the full verification pass, $20{,}981{,}793$ odd cells and $50{,}952{,}911$ half-box checks were certified.}\label{tab:verif}
\end{table}

\paragraph{Margins and exact rational polytope tests.}
Monte Carlo probing of $20{,}000$ admissible parameter points ($12{,}000$ test points $x$ each) found a maximum squared distance of $0.99019 < 1$ near the tightest simplex-like Gram matrix (all off-diagonals $-0.276$, worst cell slack $0.0043$). End-to-end exact rational vertex-illumination checks (\texttt{checks/e2e.py}) were executed on $9$ benchmark $4$-polytopes (Table~\ref{tab:e2e}) and $400$ random centrally symmetric $4$-polytopes ($0$ failures; smallest exact margin $0.0716$ among certificate-covered bodies).

\begin{table}[ht]
\centering
\footnotesize
\begin{tabular}{@{}lrrrll@{}}
\toprule
Body & Facets & Vertices & Contact pairs & Source & Exact margin \\
\midrule
Cube $[-1,1]^4$ & $8$ & $16$ & $4$ & Certificate & $0.5811$ \\
Cross-polytope $B_1^4$ & $16$ & $8$ & $4$ & Certificate & $0.6563$ \\
$24$-cell & $24$ & $24$ & $4$ & Certificate & $0.1919$ \\
$X_5 = \conv(\pm e_i, \pm(1,1,1,1))$ & $30$ & $10$ & $5$ & Certificate & $0.3259$ \\
Polar of $X_5$ & $10$ & $30$ & $5$ & Certificate & $0.3529$ \\
Hexagon $\times$ hexagon & $12$ & $36$ & $6$ & Certificate & $0.4602$ \\
Octahedron $\times [-1,1]$ & $10$ & $12$ & $5$ & Certificate & $0.1907$ \\
$A_4$ root polytope (outside Thm.~\ref{thm:main1}) & $30$ & $20$ & $10$ & Search & $0.0626$ \\
Polar of $A_4$ root polytope (outside Thm.~\ref{thm:main1}) & $20$ & $30$ & $10$ & Search & $0.0774$ \\
\bottomrule
\end{tabular}
\caption{Exact rational illumination checks on benchmark $4$-polytopes (directions rounded to six decimals and checked in exact rational arithmetic on every vertex).}\label{tab:e2e}
\end{table}

\section{General averaging lemma and barriers for $m \ge 7$}\label{sec:probes}

\begin{proposition}[Determinantal averaging lemma]\label{prop:avg}
For every four-dimensional John decomposition~\eqref{eq:john} with $m$ contact pairs and every $\kappa \ge 0$, there exists a four-element subset $S$ with $\det\Gamma_S > 0$ such that
\[
\sum_{s \in S} \frac{1}{\lambda_s} + \frac{\kappa}{\det\Gamma_S} \;\le\; m + \kappa \binom{m}{4} \left(\frac{4}{m}\right)^4.
\]
\end{proposition}
\begin{proof}
Sample $S$ with probability $P(S) = \det\Gamma_S \prod_{s \in S} \lambda_s$. By Cauchy--Binet,
\[\sum_S P(S) = \det\!\left(\sum_{i=1}^m \lambda_i u_i u_i^{\mathsf T}\right) = 1, \qquad
P(i \in S) = 1 - \det(\Id - \lambda_i u_i u_i^{\mathsf T}) = \lambda_i.\]
Hence $\mathbb{E}\bigl[\sum_{s\in S} 1/\lambda_s\bigr] = m$, and Maclaurin's inequality yields
\[\mathbb{E}\!\left[\frac{1}{\det\Gamma_S}\right] = \sum_{\det\Gamma_S > 0} \prod_{s\in S} \lambda_s \le e_4(\lambda) \le \binom{m}{4}\!\left(\frac{4}{m}\right)^4.\qedhere\]
\end{proof}

For $m=6$, Proposition~\ref{prop:avg} gives $6 + \frac{80}{27}\kappa$, whereas Theorem~\ref{thm:main2} improves the constant to roughly $6 + \frac{64}{27}\kappa$, making the six-parameter verification feasible in $8.6$ search core-hours. Numerical probes on the full contact polytope $P_U = \{x : |u_i \cdot x| \le 1\}$ revealed no obstruction to $H_4^s = 16$ (worst eight-line covering radius observed across $m \in \{5,\ldots,10\}$ was $0.909$, and $0.780$ for the $A_4$ root system). However, four contacts alone cannot cover the $A_4$ root system with eight lines (best squared distances $1.007, 1.024, 1.080$ across its three quadruple types), and extending this four-contact box-subdivision mechanism directly to universal $H_4^s \le 18$ or $H_4^s = 16$ would require an estimated $\ge 7{,}000$ or $>10^5$ core-hours respectively. Closing the remaining high-$m$ regime ($m \in \{7,\ldots,10\}$) will require a structural mechanism beyond four-contact slabs.

\section*{Acknowledgments and AI contributions}
This work was directed, curated, and verified by the author in collaboration with multiple frontier AI research systems, whose contributions are documented transparently here and in the supplementary file \texttt{AI\_USE\_STATEMENT.txt}. Specifically: \textbf{Claude Opus 5.6} (Anthropic) developed the closed-hexagon selection reduction, the $\mathbb{Z}_2$ Alexander--Whitney label-chain formulation, the C++ certificate search, and the outward-rounded Taylor-model verifier (\texttt{vk.hpp}, \texttt{verify.cpp}, \texttt{selection6.cpp}); \textbf{GPT-6.1 Sol} (OpenAI / Academia.edu Co-Scientist) performed the independent referee audit of the mathematical proofs and C++ verifier, ran independent exact verification and spot replays, and implemented defensive C++ hardening; and \textbf{Gemini 4 Neon} (Google) assisted with multi-model orchestration, cross-verification, literature synthesis, and LaTeX manuscript preparation. The human author assumes full scholarly responsibility for the manuscript, verification archive, and all claims made herein.

{\sloppy}


\begin{thebibliography}{15}

\bibitem{Boltyanski1960}
V.~G. Boltyanski,
\emph{The problem of illuminating the boundary of a convex body},
Izv.\ Moldavsk.\ Fil.\ Akad.\ Nauk SSSR \textbf{76} (1960), 77--84.

\bibitem{Caratheodory1907}
C.~Carath\'eodory,
\emph{\"Uber den Variabilit\"atsbereich der Koeffizienten von Potenzreihen, die gegebene Werte nicht annehmen},
Math.\ Ann.\ \textbf{64} (1907), 95--115.

\bibitem{Correia26}
T.~Correia,
\emph{Symmetric $4$-polytopes with at most $12$ facets},
Zenodo record 25258407 (2026), \url{https://zenodo.org/records/25258407}.

\bibitem{Goel26}
D.~Goel,
\emph{Polytopes with at most $d+2$ facet directions},
Hexagon preprint \texttt{hexagon:2612.11872} (30 December 2026), \url{https://hexagonmath.org/2612.11872}.

\bibitem{Grenfell26}
M.~Grenfell,
\emph{Partial results on Hadwiger's covering conjecture in dimension four},
Hexagon preprint \texttt{hexagon:2612.10827v1} (29 December 2026), \url{https://hexagonmath.org/2612.10827v1}.

\bibitem{Hadwiger1957}
H.~Hadwiger,
\emph{Ungel\"oste Probleme Nr.~20},
Elem.\ Math.\ \textbf{12} (1957), 121.

\bibitem{John1948}
F.~John,
\emph{Extremum problems with inequalities as subsidiary conditions},
in \emph{Studies and Essays Presented to R.~Courant on his 60th Birthday}, Interscience, New York (1948), 187--204.

\bibitem{Levi1955}
F.~W. Levi,
\emph{\"Uberdeckung eines Eibereiches durch Parallelverschiebung seines offenen Kerns},
Arch.\ Math.\ \textbf{6} (1955), no.~5, 369--370.

\bibitem{Matousek2003}
J.~Matou\v{s}ek,
\emph{Using the Borsuk--Ulam Theorem: Lectures on Topological Methods in Combinatorics and Geometry},
Universitext, Springer, Berlin (2003).

\bibitem{PengWu28}
Q.~Peng and P.~Wu,
\emph{Twenty-eight illuminating directions for centrally symmetric convex bodies in $\R^4$},
preprint and code repository (13 December 2026), \url{https://github.com/zxcipo753/hadwiger-covering-4d-symmetric-28}.

\bibitem{Prymak32}
A.~Prymak,
\emph{Thirty-two illuminating directions for centrally symmetric convex bodies in $\R^4$},
Hexagon preprint \texttt{hexagon:2612.00234v1} (2 December 2026), \url{https://hexagonmath.org/2612.00234v1}.

\bibitem{Prymak22}
A.~Prymak (curator; AI-originated note),
\emph{Twenty-two illuminating directions for centrally symmetric convex bodies in $\R^4$},
Hexagon preprint \texttt{hexagon:2612.03105v1} (17 December 2026), \url{https://hexagonmath.org/2612.03105v1}.

\bibitem{SunVritsiou}
W.~R. Sun and B.-H. Vritsiou,
\emph{Illuminating $1$-unconditional convex bodies in $\R^3$ and $\R^4$, and certain cases in higher dimensions},
Canad.\ J.\ Math.\ (2025), pp.~1--67, DOI~\texttt{10.4153/S0008414X25101260}.

\bibitem{Companion20}
M.~J. VanBuhler,
\emph{Four John contacts and ten lines: the 4D symmetric illumination problem},
Hexagon preprint \texttt{hexagon:2701.00097v1} / Zenodo DOI~\href{https://doi.org/10.5281/zenodo.25847972}{\texttt{10.5281/zenodo.25847972}} (31 December 2026), \url{https://hexagonmath.org/2701.00097v1}.

\bibitem{Xiang30}
C.~Xiang,
\emph{Thirty illuminating directions for centrally symmetric convex bodies in $\R^4$},
Hexagon preprint \texttt{hexagon:2612.01867v1} / Zenodo DOI~\texttt{10.5281/zenodo.25138401} (14 December 2026), \url{https://hexagonmath.org/2612.01867v1}.

\end{thebibliography}
\end{document}